\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\DKL}{D_{\mathrm{KL}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\zero}{\varnothing}
\newcommand{\tp}{\top}
\newcommand{\Hp}{H_+}

\title[A barrier for posterior resampling]{A barrier for posterior resampling in the\\ entropy approach to the union-closed sets conjecture}
\author{Jing Qian}
\address{Independent Researcher}
\date{December 29, 2026}

\begin{document}
\begin{abstract}
Entropy proofs of frequency bounds for union-closed families look for an operation that produces from independent copies of a random set $X$ a union with more entropy than $X$. We study two families of operations that use only observed unions. In the first, one observes the union of several copies, redraws copies from the posterior law, and repeats this any number of times, with at least two copies each time. In the second, independent copies sit on the vertices of a graph, all edge unions are observed, and one vertex is redrawn several times. We construct a single random set, with union-closed support and all element frequencies below $0.41401$, for which every one of these operations strictly decreases entropy. For operations of the first kind that start from two copies, another such random set has all frequencies below $0.40354$. Consequently such operations alone cannot prove a frequency bound of $0.41401$, even if the operation is chosen after seeing the law. For any finite list of the operations the random set can instead be taken uniform on its support, which is then not union-closed. The laws are not uniform on union-closed families, so the results restrict a method and say nothing against the conjecture. The proof uses finitely many inequalities verified in interval arithmetic.
\end{abstract}
\maketitle

\section{Introduction}

A finite family $\mathcal F$ of finite sets is \emph{union-closed} if $A\cup B\in\mathcal F$ for all $A,B\in\mathcal F$. Frankl's conjecture states that if $\mathcal F$ has a nonempty member, then some element lies in at least half of the members. Gilmer~\cite{Gilmer} proved the first constant lower bound by an entropy argument. If $X$ is uniform on $\mathcal F$, then any random set $U$ with values in $\mathcal F$ satisfies $H(U)\le H(X)$. So a frequency bound $c$ follows if, for every nonconstant $X$ with all frequencies below $c$, one can produce from copies of $X$ a union $U$ with $H(U)>H(X)$. With $U$ the union of two independent copies this gives $(3-\sqrt5)/2\approx0.38197$~\cite{AHS,ChaseLovett,Pebody,Sawin}. Further couplings gave small improvements~\cite{Cambie,Liu,Sawin,Yu}.

Several recent preprints go further by \emph{posterior resampling}. One observes a union of independent copies, draws new copies from their conditional law given the observation, and takes unions again. Bounds at and beyond $2/5$ have been announced in this way \cite{Correia,Long,Qian,Wang,YangZhang}. It is natural to ask how far the idea can go, for instance if the resampling is iterated many times with many copies.

\subsection*{The operations}
All random sets are finite, and we identify a set with its indicator word. Let $X$ be a random word.

\begin{definition}[Towers]
Let $r_0,r_1,\dots,r_h\ge2$ be integers. Draw $r_0$ independent copies of $X$ and let $Z_0$ be their union. Given $Z_{i-1}$, draw $r_i$ copies, conditionally independent, each from the conditional law of the first copy of round $i-1$ given $Z_{i-1}$. Let $Z_i$ be their union. The \emph{tower} with arities $(r_0,\dots,r_h)$ has output $Z_h$.
\end{definition}

Every copy in every round has the law of $X$, and $Z_i\subseteq Z_{i-1}$.

\begin{definition}[Graph experiments]
Let $\Gamma$ be a finite simple graph with a designated vertex $o$, and let $s\ge2$. Put independent copies $X_v$ of $X$ on the vertices, and let $O=(X_u\cup X_v)_{uv\in E(\Gamma)}$. Given $O$, draw $s$ conditionally independent words from the conditional law of $X_o$. The output is their union.
\end{definition}

If $X$ is uniform on a union-closed family, all outputs lie in the family. A tower $(r,s)$ and a graph experiment on one edge coincide when $r=2$.

\subsection*{Results}

\begin{theorem}\label{thm:main}
There is a random word $X$ with union-closed support and with all element frequencies strictly below $0.41401$ such that $H(U)<H(X)$ for the output $U$ of every tower and of every graph experiment.
\end{theorem}

The word is fixed before the operation. There is no bound on the depth, the arities, the graph or the number of draws.

\begin{theorem}\label{thm:binary}
There is a random word $X$ with union-closed support and with all element frequencies strictly below $0.40354$ such that $H(U)<H(X)$ for the output $U$ of every tower with $r_0=2$.
\end{theorem}

In Theorem~\ref{thm:main} and Theorem~\ref{thm:binary} the law is not uniform. Uniformity can be had at the price of closure, for finitely many operations at a time.

\begin{corollary}\label{cor:uniform}
For every finite list of towers and graph experiments there is a random word $X$, uniform on its support, with all element frequencies strictly below $0.41401$, such that $H(U)<H(X)$ for the output $U$ of each operation in the list.
\end{corollary}

The word in Theorem~\ref{thm:main} combines two kinds of blocks, and for this construction the constant is nearly optimal.

\begin{proposition}\label{prop:sharp}
The function $x\mapsto h((1-x)^2)-h(x)+(1-2x)(1-x)h'(x)$ has a unique zero $c^\ast$ in $(0.3,0.5)$, and $0.41400078663<c^\ast<0.41400078664$. For every $c<c^\ast$ the construction of Section~\ref{sec:law}, with any fixed weight $\lambda>0$, fails for large $L$: some graph experiment strictly increases entropy.
\end{proposition}

Here $h(x)=-x\log x-(1-x)\log(1-x)$. Logarithms are natural.

\subsection*{What the theorems do not say}
They do not give an upper bound for the constant in Frankl's problem. If $X$ were uniform \emph{and} had union-closed support, $H(U)\le H(X)$ would hold for trivial reasons, and frequencies below $1/2$ would refute the conjecture. The word in Theorem~\ref{thm:main} is not uniform, and the one in Corollary~\ref{cor:uniform} does not have union-closed support. A proof that uses both properties is not affected.

The operations considered use only unions as observations. Several of the recent arguments also reveal labels attached to the elements, or couple the copies in other ways \cite{Correia,Long,YangZhang}. Such operations are not covered. Some restriction is unavoidable. Peng~\cite{Peng} proved that Sawin's question, whether \emph{some} coupling of two copies always increases entropy, is equivalent to Frankl's conjecture, so a barrier for arbitrary couplings would refute the conjecture. The operations are applied to the law of $X$ itself, so an argument that first conditions or reweights $X$ is outside the scope too. We also do not treat unions of draws at different vertices of a graph, or observations of unions of three or more vertices.

An average of the entropies of several operations is covered, since each of them is smaller than $H(X)$. For example, the bound in \cite{Qian} rests on a weighted average for the towers $(2)$, $(2,2)$ and $(2,2,2)$. By Theorem~\ref{thm:binary}, no inequality of that kind, with any depth and any nonnegative weights, can reach $0.40354$.

\subsection*{Related limits}
Chase and Lovett~\cite{ChaseLovett} showed that $(3-\sqrt5)/2$ is optimal for approximately union-closed families. Moffat~\cite{Moffat} gave ceilings near $0.3831$ for single-letter entropy certificates. Canli~\cite{Canli} observed that product measures satisfy all the inputs of a fibre method of Sadhu and Ursin once the frequency reaches about $0.38409$, so that arguments using only those inputs stop there (see also \cite[Section~11.2]{ChenZhang}). Mira~\cite{Mira} and Long~\cite{LongIter} studied resampling. Their limits concern comparisons at a single coordinate. In particular, for iterated resampling Long obtains thresholds below $0.411078$, and below $0.403991$ under an independence condition on the initial bits, in a local relaxation. Those thresholds are smaller than ours and allow additional signals, but the examples behind them are laws at one coordinate that are not realized by random words. Here the statements are about the entropy of whole words under actual laws, so no way of summing over coordinates can avoid them.

\subsection*{Idea}
The word has many independent ordinary bits of frequency about $c$, and one long block, the \emph{star}. A nonempty star word usually omits exactly one of $N$ positions, so it carries $\log N$ nats. The union of two different such words is full and carries nothing. A union of few copies tends to move the ordinary bits towards frequency $1/2$ and gain entropy there, but destroys star labels. Repeated or conditioned redraws restore the labels, but then the ordinary bits return to frequency $c$ as well. The proof shows that with the right relative weight the loss always wins. Long towers need a separate argument, because after very many rounds both changes tend to zero.

\section{The law}\label{sec:law}

Fix $c\in(0,\frac12)$, put $m=1-c$, and fix $\lambda>0$. The integer $L$ tends to infinity (we always take $1/L<c$), and
\[
 N=2^L,\qquad t=\frac1L,\qquad a=c-t,\qquad p=c-t,\qquad M=\Bigl\lfloor \frac{cL\log2}{\lambda}\Bigr\rfloor .
\]
A \emph{star word} is an element of $\{0,1\}^N$ that is empty ($\zero$), or omits exactly one position $i$ (the \emph{coatom} $i$), or is full ($\tp$). Two different coatoms have union $\tp$. The random star word has masses $m$ at $\zero$, $a/N$ at each coatom, and $t$ at $\tp$. The word $X=X_L$ consists of $M$ independent bits of frequency $p$, called \emph{ordinary}, and an independent star word. Its support is union-closed. The frequencies are $p<c$ at ordinary bits and $t+a(1-1/N)=c-a/N<c$ at star positions.

All blocks are independent, and unions act on each block separately. Hence in every tower or graph experiment the blocks evolve independently, and outputs are independent across blocks. Let $x$ be the output frequency of an ordinary bit, and let $\Delta_\ast$ be the output entropy minus the input entropy of the star. The \emph{score}
\[
 \mathcal S=h(x)-h(p)+\frac{\Delta_\ast}{M}
\]
equals $(H(U)-H(X))/M$. Theorems~\ref{thm:main} and~\ref{thm:binary} are proved with
\begin{equation}\label{eq:params}
 (c,\lambda)=(0.41401,\,0.20363)\qquad\text{and}\qquad(c,\lambda)=(0.40354,\,0.1217)
\end{equation}
respectively, by showing $\mathcal S<0$ for all $L\ge L_0$, where $L_0$ does not depend on the operation.

\begin{center}\fbox{\parbox{0.92\linewidth}{\textbf{Convention.} Throughout, $o(1)$ denotes a quantity bounded in absolute value by a function of $L$ alone that tends to $0$. It is uniform over all operations, over the number of rounds, and over all cuts of a tower.}}\end{center}

\subsection*{Two entropy bounds for the star}
Let $V$ be the probability that the output star word is a coatom. By symmetry the coatom is then uniform, so the output entropy is at most $\log3+V\log N$. The input entropy is at least $a\log N$. As $\log N/M\to\lambda/c$,
\begin{equation}\label{eq:score}
 \mathcal S\le h(x)-h(c)+\lambda\Bigl(\frac Vc-1\Bigr)+o(1).
\end{equation}
The second bound is needed when both terms are small. If $Q$ is supported on the support of $P$, then $H(Q)-H(P)\le-\sum(Q-P)\log P$, because the difference is $-\DKL(Q\|P)$. Suppose the output star word is coupled with a star word $Y$ of the input law so that it contains $Y$. Let $f_0$ be the probability that $Y=\zero$ and the output is not, and $f_T$ the probability that $Y$ is a coatom and the output is $\tp$. Moving mass from $\zero$ to a coatom contributes $\log(Nm/a)$, moving it from $\zero$ to $\tp$ contributes $\log(m/t)\le\log(Nm/a)$, and moving it from a coatom to $\tp$ contributes $-\log(Nt/a)$. Hence
\begin{equation}\label{eq:flux}
 \frac{\Delta_\ast}M\le\Lambda_0f_0-\Lambda_Tf_T,\qquad\Lambda_0=\frac{\log(Nm/a)}M\to\frac\lambda c,\quad\Lambda_T=\frac{\log(Nt/a)}M\to\frac\lambda c .
\end{equation}

\section{Recursions for towers}\label{sec:rec}

We regard the first round of a tower as a redraw as well: start from a formal observation that is identically full, whose copy has the law of $X$, and redraw with arity $r_0$. A \emph{cut} is a stage of the process at which a receipt $Z$ and one copy contained in it are present, including the formal start. A step has arity $s\ge2$, and we write $j=s-1$.

\subsection*{Ordinary bits}
For $A\ge0$ and $x\ge0$ put
\[
 F_A(x)=x\Bigl[1-\Bigl(\frac x{A+x}\Bigr)^{s-1}\Bigr]\quad(F_A(0)=0).
\]
If the receipt has frequency $p+v$ at an ordinary bit, then the copy is $0$ with conditional probability $v/(p+v)$ when the receipt is $1$. So the next excess is $F_p(v)$, starting from $v=1-p$. We compare with the \emph{ideal excess} $d$, which starts from $d=m$ and evolves by $F_c$. After one step of arity $s$ from the start, $d=m-m^s$. After a step of arity $2$,
\begin{equation}\label{eq:binary}
 d'=\frac{cd}{c+d},\qquad mc-d'=c^2\Bigl(\frac1{c+d}-1\Bigr)\ge0 .
\end{equation}

The function $F_A$ is nondecreasing and $1$-Lipschitz in $x$, since its derivative is $1-q^{s-1}[s-(s-1)q]$ with $q=x/(A+x)\in[0,1]$. We have $F_A(\theta x)=\theta F_{A/\theta}(x)$. Hence the ratios $v/p$ and $d/c$ both evolve by $F_1$, and $v/p\ge d/c$ holds at the start, so it persists:
\begin{equation}\label{eq:vd}
 p+v\ge\frac pc(c+d).
\end{equation}

\subsection*{The star}
At a cut let
\begin{gather*}
 V=\PP(Z\text{ is a coatom}),\qquad B=\PP(\text{copy}=\zero,\ Z\text{ is a coatom}),\\
 T=\PP(Z=\tp),\qquad D=\PP(\text{copy}=\zero,\ Z=\tp),\qquad E=\PP(\text{copy is a coatom},\ Z=\tp),
\end{gather*}
and $J=E+t=T-D$. The copy has the input law, so $V-B=c-J$. At the start $T=1$, $D=m$, $E=a$ and $V=B=0$.

By symmetry under permutations of the $N$ positions, given that $Z$ is a coatom the copy is $\zero$ with probability $\xi=B/V$ and equals $Z$ otherwise. Given $Z=\tp$, the copy is $\zero$ with probability $y=D/T$, each coatom with probability $w/N$ where $w=E/T$, and $\tp$ with probability $t/T$. Put $z=y+w/N$.

\begin{lemma}\label{lem:rec}
After a step of arity $s=j+1$,
\begin{align*}
 V'&=V(1-\xi^s)+TN(z^s-y^s),\\
 B'&=B(1-\xi^{j})+TNy(z^{j}-y^{j}),\\
 D'&=D\,[1-z^j-(N-1)(z^j-y^j)],\\
 E'&=E(1-z^j),\\
 T-T'&=T[y^s+N(z^s-y^s)].
\end{align*}
\end{lemma}
\begin{proof}
From $Z=\tp$ the new receipt is the coatom $i$ exactly when all $s$ draws lie in $\{\zero,i\}$ and not all are $\zero$, which has probability $z^s-y^s$. It is $\zero$ with probability $y^s$. This gives $V'$ and $T-T'$. If the first draw is $\zero$, the same count applies to the other $j$ draws, which gives $B'$ and $D'$. If the first draw is the coatom $i$, the new receipt is $\tp$ unless the other draws all lie in $\{\zero,i\}$, which gives $E'$. The visible case is similar.
\end{proof}

In particular $D$, $E$, $T$ and $J$ are nonincreasing, and $E>0$ at every cut because $z<1$. For $A\ge0$ and $v\ge0$ let
\[
 G_A(v)=v-\frac{(v-A)_+^{\,s}}{v^{s-1}},\qquad G_A(0)=0 .
\]
It is nondecreasing and $1$-Lipschitz in $v$, nondecreasing in $A$, homogeneous of degree one in $(A,v)$, and $G_A(A+x)=A+F_A(x)$ for $x\ge0$. Lemma~\ref{lem:rec} and $B=V-(c-J)$ give
\begin{equation}\label{eq:inj}
 V'\le G_{c-J}(V)+(T-T'),\qquad B'\le F_{c-J}(B)+(D-D').
\end{equation}
Indeed $V\xi^s=B^s/V^{s-1}$, the increment $TN(z^s-y^s)$ is at most $T-T'$, and $D-D'=Ty[Nz^j-(N-1)y^j]\ge TNy(z^j-y^j)$.

Let $S=B+D$. Then $V+T=c+S$ is the probability that the receipt is nonempty. Lemma~\ref{lem:rec} gives $S-S'=V\xi^s+Ty^s$. By convexity this is at least $S^s/(c+S)^{s-1}$, so $S'\le F_c(S)$. As $S=m=d$ at the start,
\begin{equation}\label{eq:Sd}
 V+T=c+S\le c+d\qquad\text{at every cut.}
\end{equation}

\section{The late regime}\label{sec:late}

This section handles arbitrarily long towers. Recall $t=1/L$.

\begin{proposition}\label{prop:late}
Let $(c,\lambda)$ be one of the pairs \eqref{eq:params}. There are $L_1$ and $\eta(L)\to0$ such that the following holds for $L\ge L_1$. Suppose that at some cut, called cut $0$,
\begin{equation}\label{eq:cut0}
 D_0\le t,\qquad E_0\ge0.16 .
\end{equation}
Then $\mathcal S<0$ at every later cut with $E<E_0-\eta(L)$.
\end{proposition}
\begin{proof}
\emph{Step 1.} We claim that at cut $0$ and all later cuts
\begin{equation}\label{eq:DE}
 D\le50tE^2,\qquad z\le100tE .
\end{equation}
The first holds at cut $0$. It implies the second, since $T\ge E$ and $T\ge t$ give $z\le D/E+E/(Nt)$ and $1/(Nt)\le50t$ for large $L$. It also implies $(N-2)E\ge ND$ for large $L$, that is, $(N-1)w/N\ge z$, so
\[
 (N-1)(z^j-y^j)\ge(N-1)z^{j-1}(z-y)=(N-1)z^{j-1}\frac wN\ge z^j .
\]
By Lemma~\ref{lem:rec}, $D'\le D(1-2z^j)\le D(1-z^j)^2$, while $E'=E(1-z^j)$. So $D/E^2$ does not increase.

\emph{Step 2.} Let $\kappa=0.005$ and $\eta(L)=10^8t$. Consider the first cut with $E<E_0-\eta$. We claim that the ordinary excess $v$ and $S$ are at most $\kappa$ there. In a step, $v$ drops by $v^{s}/(p+v)^{s-1}\ge v^{j+1}$, and $S$ drops by at least $V\xi^s\ge B^{j+1}$. If one of the two exceeded $\kappa$ at that cut, it did so at all earlier cuts, and in the case of $S$ we had $B\ge\kappa-t\ge\kappa/2$. As the total drop is at most $1$, the steps from cut $0$ to that cut would satisfy $\sum(\kappa/2)^{j+1}\le1$. But by \eqref{eq:DE} the total drop of $E$ is at most
\[
 \sum z^j\le\sum(100t)^j\le\frac{100t}{(\kappa/2)^2}\sum(\kappa/2)^{j+1}<\eta
\]
for large $L$, a contradiction. At this cut $E\ge(E_0-\eta)(1-100t)\ge0.15$, so $v,B\le E/10$.

\emph{Step 3.} We claim that $v,B\le E/10$ persists at all later cuts. Since $F_p$ is nondecreasing and $p+E/10<1$,
\[
 v'\le F_p(E/10)\le\tfrac E{10}\bigl(1-(E/10)^j\bigr)\le\tfrac E{10}(1-z^j)=\tfrac{E'}{10}.
\]
The same estimate for $F_{c-J}$ and \eqref{eq:inj} show that it suffices for $B$ that $D-D'\le\frac E{10}[(E/10)^j-z^j]$. By Lemma~\ref{lem:rec} and $N(z^j-y^j)\le jwz^{j-1}$,
\[
 D-D'\le D(z^j+jz^{j-1})\le50tE^2(j+1)(100tE)^{j-1}=5000t\,(j+1)(1000t)^{j-1}\Bigl(\frac E{10}\Bigr)^{j+1}.
\]
For large $L$ the factor before $(E/10)^{j+1}$ is at most $10^4t\le\frac12$, while $(E/10)^j-z^j\ge\frac12(E/10)^j$ by \eqref{eq:DE}.

\emph{Step 4.} Apply \eqref{eq:flux} to the copy and the receipt. Then $f_0=B+D$ and $f_T=E$. With $h(p+v)-h(p)\le h'(p)v$,
\[
 \mathcal S\le h'(p)\frac E{10}+\Lambda_0\Bigl(\frac E{10}+50tE^2\Bigr)-\Lambda_TE .
\]
The right side divided by $E$ is at most a quantity that depends only on $L$ and tends to $\frac1{10}\bigl(h'(c)-9\lambda/c\bigr)$, which is negative (Lemma~\ref{lem:num}(a)). As $E>0$, $\mathcal S<0$ for large $L$, uniformly.
\end{proof}

\section{The scalar barrier and towers with a binary start}\label{sec:barrier}

Let $\Hp(x)=h(\max(x,\tfrac12))$, which is nonincreasing. For $\varepsilon>0$ define
\begin{equation}\label{eq:W}
 W(d)=c+\frac{h(c)-\varepsilon-\Hp(c+d)}\lambda\qquad(0\le d\le mc).
\end{equation}
It is nondecreasing and convex, constant for $d\le\frac12-c$, with derivative $h'(m-d)/\lambda$ afterwards.

\begin{lemma}\label{lem:num}
For both pairs \eqref{eq:params}, with $\varepsilon=5\cdot10^{-6}$ and $\varepsilon=10^{-7}$ respectively:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $c^2>0.16$ and $h'(c)<9\lambda/c$;
\item $W(0)>0$ and $W(mc)\ge m$;
\item $F_m(W(d))\le W(F_c(d))$ for all $s\ge2$ and $0\le d\le mc$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts (a) and (b), and part (c) for $s=2,3$, are verified by interval arithmetic (Section~\ref{sec:cert}). Let $s\ge4$. If $d\le\frac12-c$, then $W(F_c(d))=W(d)\ge F_m(W(d))$. Otherwise put $u=W(d)$, $\zeta=u/(m+u)$ and $y=d/(c+d)$. The program verifies $\zeta>y$ and $u\zeta^3>W'(d)\,d\,y^3$. Hence $u\zeta^{s-1}>W'(d)\,d\,y^{s-1}$, and by convexity
\[
 W(F_c(d))\ge W(d)-W'(d)\,d\,y^{s-1}>u-u\zeta^{s-1}=F_m(W(d)).\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:early}
Let $(c,\lambda)$ be one of the pairs \eqref{eq:params}. Suppose that at a cut $0$ of a tower \eqref{eq:cut0} holds, the ideal excess satisfies $d_0\le mc$, and
\begin{equation}\label{eq:start}
 E_0\ge c^2-o(1),\qquad V_0\le c\,(m+W(d_0))+o(1).
\end{equation}
Then $\mathcal S<0$ at cut $0$ and at every later cut, for all $L\ge L_2$, where $L_2$ depends only on the $o(1)$ terms.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:late} we only need cuts with $E\ge E_0-\eta(L)$. Up to such a cut, $c-J=c-t-E\le A_1$ with $A_1=cm+o(1)$, $A_1\ge cm$. The sum of $T-T'$ from cut $0$ is at most $D_0+\eta=o(1)$. Let $U_0=\frac{A_1}m(m+W(d_0))$ and $U'=G_{A_1}(U)$ with the arities of the tower. Homogeneity and Lemma~\ref{lem:num}(c) give by induction
\[
 U\le\tfrac{A_1}m(m+W(d)),
\]
because $G_{A_1}\bigl(\tfrac{A_1}m(m+W(d))\bigr)=\tfrac{A_1}m(m+F_m(W(d)))$. By \eqref{eq:inj} and the monotonicity and Lipschitz properties of $G$, $V\le U+(V_0-U_0)_++\sum(T-T')$. So $V\le c(m+W(d))+o(1)$ at all cuts considered.

By \eqref{eq:vd} and uniform continuity of $\Hp$, the output frequency $x=p+v$ satisfies $h(x)\le\Hp(c+d)+o(1)$. Now \eqref{eq:score} and \eqref{eq:W} give
\[
 \mathcal S\le\Hp(c+d)-h(c)+\lambda(m+W(d)-1)+o(1)=-\varepsilon+o(1).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:binary}]
Let cut $0$ be the receipt of the first round, of arity $2$. Then $d_0=mc$. Lemma~\ref{lem:rec} at the start values gives
\[
 D_0=m(1-a-m)=mt,\qquad E_0=a\Bigl(1-m-\frac aN\Bigr)\to c^2,\qquad V_0=2ma+\frac{a^2}N .
\]
So \eqref{eq:cut0} holds, and \eqref{eq:start} holds because $V_0\le2cm+o(1)\le c(m+W(mc))+o(1)$. Apply Proposition~\ref{prop:early}.
\end{proof}

\section{Towers with arbitrary arities}\label{sec:towers}

From here on $(c,\lambda)=(0.41401,0.20363)$. If the first steps have arity at least three, $D$ can stay large for many rounds and \eqref{eq:cut0} fails. We control the quantity
\[
 \mathcal K=\frac{J^2}T,\qquad\text{and put}\qquad q=c-J,\quad u=\frac JT=1-y .
\]
At the start $\mathcal K=c^2$ and $q=0$.

\begin{lemma}\label{lem:A}
For $L$ large, $\mathcal S<0$ at every cut with $T\ge c^2+0.006$.
\end{lemma}
\begin{proof}
Let $x_\ast=0.62054$, so $h'(x_\ast)<0$. By concavity and \eqref{eq:vd}, $h(p+v)\le h(x_\ast)+h'(x_\ast)(c+d-x_\ast)+o(1)$. By \eqref{eq:Sd}, $V\le c+d-T$. With \eqref{eq:score},
\[
 \mathcal S\le h(x_\ast)+h'(x_\ast)(x-x_\ast)-h(c)+\lambda\Bigl(\frac{x-c^2-0.006}c-1\Bigr)+o(1),\qquad x=c+d .
\]
The main term is affine in $x\in[c,1]$ and is negative at $x=c$ and $x=1$ (Section~\ref{sec:cert}).
\end{proof}

\begin{lemma}\label{lem:B}
Let $L$ be large. Consider a tower up to a cut such that all steps before it have arity at least three and start from cuts with $D>t$. Then at this cut
\begin{equation}\label{eq:B}
 \mathcal K\ge c^2+0.18\,q,\qquad\text{and}\qquad\mathcal K\ge c^2+0.25\,q\ \text{ if }q\le0.034 .
\end{equation}
Consequently $J\ge(c^2+0.18c)/1.18>0.208$, and $T\ge J>c^2+0.006$.
\end{lemma}
\begin{proof}
We use induction over the steps. Assume \eqref{eq:B} at a cut with $D>t$, followed by a step with $j=s-1\ge2$. Since $T\le1$, $u^2=\mathcal K/T\ge c^2$, so $u\in[c,1]$. Also $\mathcal K=uJ\le J\le T$, which gives the last assertion at this cut. Put
\[
 l=J-J',\qquad e=\frac lT=wz^j,\qquad b=\frac{T-T'}l .
\]
Direct computation gives
\begin{equation}\label{eq:Kinc}
 \frac{\mathcal K'-\mathcal K}l=\frac{u^2b-2u+e}{1-be},\qquad 1-be=\frac{T'}T>0 .
\end{equation}
This is greater than $\alpha$ if and only if $u^2b-2u+e-\alpha(1-be)>0$, and the left side is increasing in $b$ and $e$.

\emph{Lower bounds.} By Lemma~\ref{lem:rec}, $b=[y^{j+1}+w\sum_{i=0}^jz^{j-i}y^i]/(wz^j)$. We have $y=D/T>t$, so $1\ge y/z\ge(1+1/(Nt))^{-1}=1-o(1)$. Since $w\le u$ and $y/w\ge(1-u)/u$, for $2\le j\le6$
\[
 b\ge\Bigl(\frac yz\Bigr)^j\Bigl(j+1+\frac yw\Bigr)\ge j+\frac1u-o(1),\qquad e\ge\Bigl(u-\frac tT\Bigr)(1-u)^j\ge u(1-u)^j-o(1).
\]
For $j\ge7$, keeping the terms $i\le7$ of the sum gives $b\ge8(y/z)^7\ge7$.

\emph{Choice of $\alpha$.} Let
\[
 \varphi_{j,\alpha}(u)=ju^2-u-\alpha+(1-u)^j\bigl(u+\alpha(ju+1)\bigr).
\]
This is $u^2b-2u+e-\alpha(1-be)$ at $b=j+1/u$, $e=u(1-u)^j$. The program verifies
\begin{equation}\label{eq:phi}
 \varphi_{2,0.18}>0,\quad\varphi_{3,0.25}>0\ \text{ on }[c,1],\qquad\varphi_{2,0.25}>0\ \text{ on }[0.52,1].
\end{equation}
For $4\le j\le6$ we drop $e$ and use $4u^2-u-0.25>0$ on $[c,1]$. For $j\ge7$ we use $7u^2-2u-0.25>0$ on $[c,1]$. These inequalities hold with a positive margin, so for large $L$ the quotient \eqref{eq:Kinc} is at least $0.18$ in all cases, and at least $0.25$ unless $j=2$ and $u<0.52$. In the exceptional case suppose $q'\le0.034$. Then $J\ge J'\ge c-0.034$, and
\[
 q'\ge l=Ez^2\ge(J-t)(1-u)^2\ge(c-0.034-t)\,0.48^2>0.034
\]
for large $L$, a contradiction. As $q'-q=l$ and $q$ is nondecreasing, \eqref{eq:B} follows at the next cut.

The bound for $J$ follows from $J\ge\mathcal K\ge c^2+0.18(c-J)$.
\end{proof}

\begin{lemma}\label{lem:C}
Let a step of arity two start from a cut satisfying \eqref{eq:B}, with quantities $V,T,D,J,d$ and so on, and denote the values after it by a subscript $0$. Then
\[
 D_0\le t,\qquad E_0\ge\mathcal K-o(1),\qquad V_0\le2c-2\mathcal K-\frac{q^2}V+o(1),
\]
where the fraction is $0$ if $V=0$. If $q\le0.034$, then also $V_0\le c\,(m+W(d_0))+o(1)$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:rec} with $j=1$ gives $D_0=D(1-y-w)=Dt/T\le t$ and $E_0=E(1-z)=(J-t)(u-w/N)\ge\mathcal K-t-1/N$. Further, $S-S_0=B^2/V+D^2/T$ with $B=V-q$ and $D=T-J$. Hence $S_0=c-\mathcal K-q^2/V$, and $V_0=c+S_0-T_0$ with $T_0\ge E_0+t\ge\mathcal K-1/N$. This proves the first part.

Let $q\le0.034$, $\rho=0.476$ and $P=V+T\le1$. We claim
\begin{equation}\label{eq:C}
 2(\mathcal K-c^2)+\frac{q^2}V\ge\rho^2\Bigl(\frac1P-1\Bigr).
\end{equation}
Put $Y=2\mathcal K-2c^2+\rho^2>0$. By the Cauchy--Schwarz inequality $(T+V)(Y+q^2/V)\ge(\sqrt{TY}+q)^2$, so it suffices that $\sqrt{TY}\ge\rho-q$. Here $T=(c-q)^2/\mathcal K$, and
\[
 TY=(c-q)^2\Bigl(2-\frac{2c^2-\rho^2}{\mathcal K}\Bigr)
\]
increases with $\mathcal K$ because $\rho^2<2c^2$. By \eqref{eq:B} we may insert $\mathcal K=c^2+q/4$, and it remains to see that
\[
 \Bigl(\frac q2+\rho^2\Bigr)(c-q)^2-\Bigl(c^2+\frac q4\Bigr)(\rho-q)^2=q\Bigl(A_0+B_0q+\frac{q^2}4\Bigr)\ge0,
\]
with $A_0=\frac{c^2}2-2\rho^2c+2c^2\rho-\frac{\rho^2}4$ and $B_0=\rho^2-c-c^2+\frac\rho2$. This holds since $B_0<0$ and $A_0+0.034B_0>0$.

By \eqref{eq:Sd} and \eqref{eq:binary}, $1/P-1\ge1/(c+d)-1=(mc-d_0)/c^2$. The first part and \eqref{eq:C} give
\[
 V_0\le2cm-\frac{\rho^2}{c^2}(mc-d_0)+o(1).
\]
By convexity $W(d_0)\ge m-W'(mc)(mc-d_0)$, and $W'(mc)=h'(m^2)/\lambda<\rho^2/c^3$ (Section~\ref{sec:cert}). The claim follows.
\end{proof}

\begin{proposition}\label{prop:towers}
For $L$ large, $\mathcal S<0$ for every tower.
\end{proposition}
\begin{proof}
Follow the tower from the formal start as long as the steps have arity at least three and start from cuts with $D>t$. The formal start itself is not an output. At all other cuts reached, Lemmas~\ref{lem:A} and~\ref{lem:B} give $\mathcal S<0$. If the tower does not end here, one of two things happens.

\emph{A cut with $D\le t$ is reached.} Call it cut $0$. There $E_0=J_0-t>0.2$, so \eqref{eq:cut0} holds. While $E\ge E_0-\eta(L)$ we have $T\ge E>c^2+0.006$, and Lemma~\ref{lem:A} applies. The other cuts are covered by Proposition~\ref{prop:late}.

\emph{A step of arity two occurs from a cut with $D>t$.} Call its result cut $0$. This includes the case that the first round has arity two. By Lemma~\ref{lem:C}, $D_0\le t$ and $E_0\ge\mathcal K-o(1)\ge c^2-o(1)$, so \eqref{eq:cut0} holds. If $q>0.034$, then $\mathcal K\ge c^2+0.00612$, and $T\ge E>c^2+0.006$ while $E\ge E_0-\eta(L)$ and $L$ is large. We conclude as before. If $q\le0.034$, Lemma~\ref{lem:C} gives \eqref{eq:start}, and $d_0\le mc$ by \eqref{eq:binary}. Proposition~\ref{prop:early} applies.
\end{proof}

\section{Graph experiments}\label{sec:graphs}

Let $o$ have degree $\delta$ in $\Gamma$. Let $Y^1,\dots,Y^s$ be the posterior draws. We may take $Y^1=X_o$, since $(Y^1,O)$ and $(X_o,O)$ have the same law. The observations split over the independent blocks. For the star, let $f_0,f_T$ be as in \eqref{eq:flux}, for the pair consisting of $X_o$ and the output. Degree $\delta=0$ is a tower with one round.

\begin{lemma}\label{lem:fT}
Let $\mathcal A$ be the event that all star observations at edges incident to $o$ are $\tp$. For $\delta\ge1$ and every integer $k\ge1$ with $k<N$,
\[
 f_T\ge a\Bigl(1-\frac1{k+1}\Bigr)\Bigl(c-\frac{(k+1)a}N\Bigr)^\delta-t^\delta .
\]
\end{lemma}
\begin{proof}
On $\mathcal A$, if $Y^1$ is a coatom and $Y^2\notin\{\zero,Y^1\}$, the output is $\tp$. The event $\mathcal A\cap\{Y^2=\zero\}$ has the same probability as $\mathcal A\cap\{X_o=\zero\}$, which forces all neighbours to be $\tp$, so it is at most $t^\delta$. For a coatom $i$ let $\pi_i=\PP(X_o=i\mid O)$, and let $\pi_i^\ast$ be the conditional probability given $O$ and all $X_v$, $v\ne o$. As $x(1-x)$ is concave and $\mathcal A$ is determined by $O$,
\[
 \PP(\mathcal A,Y^1=i,Y^2\ne i)=\EE[\one_{\mathcal A}\pi_i(1-\pi_i)]\ge\EE[\one_{\mathcal A}\pi_i^\ast(1-\pi_i^\ast)]=\EE[\one_{\mathcal A}\one_{X_o=i}(1-\pi_i^\ast)].
\]
Choose a set $R_i$ of $k$ coatoms different from $i$. With probability $\frac aN(c-(k+1)a/N)^\delta$ we have $X_o=i$ and all neighbours are nonempty and avoid $\{i\}\cup R_i$. Then $\mathcal A$ holds. Given all $X_v$, $v\ne o$, and $O$, all coatoms in $\{i\}\cup R_i$ are compatible and equally likely, so $\pi_i^\ast\le1/(k+1)$. Sum over $i$.
\end{proof}

\subsection*{Degree at least two}
If an ordinary output bit is $1$ and $X_o$ has a $0$ there, some posterior draw has a $1$, so all incident observations are $1$ and all neighbours have a $1$. This has probability at most $(1-p)p^\delta$. Therefore $h(x)-h(p)\le h'(p)(1-p)p^\delta$.

If the star word $X_o$ is $\zero$ and the output is not, then the neighbours' words contain a common nonempty word. So they all lie in $\{i,\tp\}$ for some coatom $i$, and
\[
 f_0\le t^\delta+N\Bigl[\Bigl(t+\frac aN\Bigr)^\delta-t^\delta\Bigr]\le t^\delta+\delta a\Bigl(t+\frac aN\Bigr)^{\delta-1}=o(1)\,p^\delta ,
\]
uniformly in $\delta\ge2$, since $\delta r^{\delta-1}\le2r$ for $r\le\frac12$.

Use Lemma~\ref{lem:fT} with $k=L$. For large $L$ we have $(L+1)a/N\le t$, so $c-(k+1)a/N\ge p$. This is why $p$ is taken smaller than $c$. Hence $f_T\ge(c-o(1))p^\delta$, uniformly in $\delta\ge2$, and by \eqref{eq:flux}
\[
 \mathcal S\le p^\delta\bigl[m\,h'(c)-\lambda+o(1)\bigr]<0
\]
for large $L$, because $m\,h'(c)<\lambda$ (Section~\ref{sec:cert}).

\subsection*{Degree one}
Let $v$ be the neighbour of $o$. Lemma~\ref{lem:fT} with $k=L$ gives $f_T\ge c^2-o(1)$. Clearly $f_0\le\PP(X_o=\zero,X_v\ne\zero)=mc$. By \eqref{eq:flux},
\begin{equation}\label{eq:deg1}
 \mathcal S\le h(x)-h(c)+\frac\lambda c(f_0-c^2)+o(1).
\end{equation}
Put $\beta=h(m^2)-h(c)+\lambda(2m-1)$. Then $\beta<0$ (Section~\ref{sec:cert}).

\emph{Many draws.} Let $g=\PP(X_o=0\mid O)$ at an ordinary bit. The output omits the bit with probability $\EE g^s$. Conditioning in addition on the bit of $X_v$ can only increase this moment. If that bit is $1$, the bit of $X_o$ is not observed, and if it is $0$, it is known. So $1-x\le(1-p)^2+p(1-p)^s$. Since $m^2<\frac12$ and $h$ is increasing on $[0,\frac12]$, there is a constant $s_0$ such that for all $s\ge s_0$ and large $L$ we have $h(x)\le h(m^2)-\beta/2$. As $f_0\le mc$, \eqref{eq:deg1} gives $\mathcal S\le\beta/2+o(1)<0$.

\emph{Few draws, and $v$ has another neighbour $v'$.} Let $s<s_0$. We claim $f_0=o(1)$. Let $X_o=\zero$ in the star, so that the edge $ov$ shows $X_v$. The case $X_v=\tp$ has probability at most $t$. Suppose the edge $ov$ shows the coatom $i$. Then $X_v=i$, and the edge $vv'$ shows $i$ or $\tp$. If the output is nonempty, one of the other $s-1$ draws equals $i$. Such a draw has the same joint law with $O$ as $X_o$. So the probability of this case is at most $s-1$ times
\begin{align*}
 &\sum_i\PP\bigl(X_o=i,\ X_v\in\{\zero,i\},\ X_v\cup X_{v'}\in\{i,\tp\}\bigr)\\
 &\qquad\le\sum_i\PP(X_o=X_v=i)+\sum_i\PP(X_o=i,\ X_{v'}\in\{i,\tp\})\le\frac{2a}N+t=o(1).
\end{align*}
By \eqref{eq:deg1}, $\mathcal S\le\log2-h(c)-\lambda c+o(1)$, which is negative (Section~\ref{sec:cert}).

\emph{Few draws, and the edge $ov$ is a component.} Let $2\le s<s_0$. An ordinary bit of the observed union is $0$ with probability $(1-p)^2$, and otherwise $X_o$ has a $0$ with conditional probability $(1-p)/(2-p)$. With $g=m/(1+m)$, the output omits the bit with probability $m^2+(1-m^2)g^s+o(1)$, which by monotonicity in $s$ is below $\frac12$ for all $s\ge2$ (Section~\ref{sec:cert}). In the star the observation is a coatom with probability at least $2ma$, and then $X_o=\zero$ with conditional probability $m/(2m+a/N)$. So $f_0\le mc-2mc\,2^{-s}+o(1)$. By concavity of $h$ and \eqref{eq:deg1},
\[
 \mathcal S\le\beta+2^{-s}\bigl[h'(m^2)(1-m^2)(2g)^s-2m\lambda\bigr]+o(1).
\]
Since $2g<1$, the bracket is largest at $s=2$, where it is negative (Section~\ref{sec:cert}). So $\mathcal S<0$ for large $L$. There are finitely many values of $s$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Combine Proposition~\ref{prop:towers} with the cases of this section, and take $L$ large.
\end{proof}

\section{Uniform laws and sharpness}\label{sec:uniform}

\begin{proof}[Proof of Corollary~\ref{cor:uniform}]
Let $P$ be the law of the word in Theorem~\ref{thm:main}. All its probabilities are rational, since $c=0.41401$ is. For $n$ a multiple of a common denominator, let $Q_n$ be uniform on the sequences in $(\operatorname{supp}P)^n$ in which every word $\omega$ occurs exactly $nP(\omega)$ times. This is $P^{\otimes n}$ conditioned on an event of probability at least $(n+1)^{-|\operatorname{supp}P|}$. So $\DKL(Q_n\|P^{\otimes n})=O(\log n)$, and $\log|\operatorname{supp}Q_n|\ge nH(P)-O(\log n)$. Element frequencies under $Q_n$ are those under $P$.

Fix an operation. Run it with input $Q_n$ and with input $P^{\otimes n}$. For the initial independent copies the divergence between the two joint laws is $O(\log n)$. If an observation $O$ and a word $Y$ have divergence $\Theta$ between their joint laws, then $O$ together with $s$ conditionally independent draws of $Y$ has divergence $\DKL(O)+s\,\DKL(Y\mid O)\le s\Theta$, and passing to functions of the variables does not increase it. So the output laws $Q_n'$ and $(P')^{\otimes n}$, where $P'$ is the output for input $P$, satisfy $\DKL(Q_n'\|(P')^{\otimes n})=O(\log n)$. The operation commutes with permutations of the $n$ blocks, so all blocks of $Q_n'$ have the same law $\overline Q_n$. By superadditivity $\DKL(\overline Q_n\|P')=O(\log n/n)$, so $\overline Q_n\to P'$ and
\[
 \limsup_n\frac{H(Q_n')}n\le\lim_nH(\overline Q_n)=H(P')<H(P)=\lim_n\frac{H(Q_n)}n .
\]
Take $n$ large enough for all operations in the list. (All words in $\operatorname{supp}Q_n$ have the same number of ones, so this support is not union-closed.)
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
Write $\Psi$ for the function in the statement and $m=1-x$. On $(0.3,0.5)$ we have $m^2<\frac12$, so $h(m^2)$ is decreasing in $x$. The terms $-h(x)$ and $(2m-1)\,m\,h'(x)$ are decreasing as well, the latter as a product of positive decreasing factors. So $\Psi$ is strictly decreasing, and the program verifies its signs at the two decimals.

Now fix $c<c^\ast$ and $\lambda>0$ in the construction. We show that $\liminf\mathcal S>0$ for some graph experiment. The output entropy of the star is at least $V\log N$ and the input entropy at most $\log3+a\log N$, so $\mathcal S\ge h(x)-h(c)+\lambda(V/c-1)-o(1)$ for each fixed operation.

For an isolated vertex and $s=2$ we have $x\to1-m^2$ and $V\to2cm$, so the limit is $\sigma_1=h(m^2)-h(c)+\lambda(2m-1)$. For a vertex with $\delta$ leaves as neighbours and $s=2$, an ordinary bit has all observations $1$ with limiting probability $c+mc^\delta$, and otherwise the bit of $X_o$ is known to be $0$. So $x\to c+v_\delta$ with
\[
 v_\delta=\frac{mc^{\delta+1}}{c+mc^\delta}.
\]
In the star, if $X_o$ is a coatom and some leaf is $\zero$, then that edge shows $X_o$, and the output is $X_o$. So $\liminf V\ge c(1-c^\delta)$, and the lower limit of $\mathcal S$ is at least $\sigma_\delta'=h(c+v_\delta)-h(c)-\lambda c^\delta$. As $\delta\to\infty$, $\sigma'_\delta/c^\delta\to m\,h'(c)-\lambda$.

If $\lambda<m\,h'(c)$, then $\sigma'_\delta>0$ for some $\delta$. Let $\lambda\ge m\,h'(c)$. If $c>0.3$, then $\sigma_1\ge\Psi(c)>0$. If $c\le0.3$, then $m^2\in[0.49,1-c]$. So $h(m^2)\ge h(c)$, since $0.49\ge c$, and $\sigma_1\ge\lambda(2m-1)>0$.
\end{proof}

Proposition~\ref{prop:sharp} concerns this pair of blocks only. Other laws might give a smaller threshold.

\section{The verified inequalities}\label{sec:cert}

The program \texttt{verify.py} accompanying this paper checks the following with outward-rounded integer interval arithmetic in units of $10^{-50}$, using only the Python standard library. Logarithms are enclosed through the series of $2\operatorname{artanh}$ with an explicit error allowance. Statements on an interval are proved by adaptive subdivision into closed cells.
\begin{enumerate}[label=(\arabic*)]
\item Lemma~\ref{lem:num}(a) and (b), and for (c) the cases $s=2,3$ and the two inequalities for $s\ge4$, for both pairs of parameters. On a cell $[d_1,d_2]$ the cases $s=2,3$ use $F_m(W(d_2))\le W(F_c(d_1))$, since both sides of (c) are nondecreasing in $d$.
\item The two endpoint inequalities in Lemma~\ref{lem:A}.
\item The inequalities \eqref{eq:phi}, the two quadratics and the final numerical bounds in Lemma~\ref{lem:B}, and $0.38001\cdot0.48^2>0.034$.
\item In Lemma~\ref{lem:C}: $\rho^2<2c^2$, $B_0<0$, $A_0+0.034B_0>0$, the polynomial identity, and $c^3h'(m^2)<\rho^2\lambda$.
\item For graphs: $m\,h'(c)<\lambda$, $\beta<0$, $\log2-h(c)<\lambda c$, $2g<1$, $m^2+(1-m^2)g^2<\frac12$, and $4h'(m^2)(1-m^2)g^2<2m\lambda$.
\item The signs of $\Psi$ at $0.41400078663$ and $0.41400078664$.
\end{enumerate}
The tightest margins are $\varepsilon$ in Lemma~\ref{lem:num}, and $\lambda-m\,h'(c)$, which is about $5\cdot10^{-5}$. A second program, \texttt{test\_models.py}, is not part of the proof. It compares the recursions of Lemma~\ref{lem:rec} and the limits in Section~\ref{sec:graphs} with exact enumeration for small $N$, evaluates the limiting score on random towers, and confirms that the first program rejects three sets of parameters for which the claims are false.

\section*{Use of AI}
The constructions, the constants and a first version of the proofs were produced with OpenAI's Astra model. Anthropic Claude audited that version, restructured the proof into the asymptotic form given here, gave the proof of Corollary~\ref{cor:uniform}, wrote both programs independently of the earlier code, and searched the literature. The author directed the work and is responsible for its content.

\end{document}